\documentclass[
  paper=a4,
  fontsize=11pt,
  headings=normal,
  bibliography=totoc
]{scrartcl}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage{mathtools}
\usepackage{amsthm}
\usepackage{newpxmath}
\usepackage{thmtools}
\usepackage{microtype}
\KOMAoptions{DIV=12}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}

\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}

\title{Integer-valued arithmetic derivatives are~never~injective}
\author{\texorpdfstring{\href{https://orcid.org/0009-0001-7732-2716}{Gakuto Furuya}}{Gakuto Furuya}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Every integer-valued function on the positive integers satisfying the product
rule takes the same value at two distinct inputs. We give an elementary
proof by constructing a common multiplier for two consecutive integers.
When $D(2)>0$, we find arbitrarily large one-step decreases
and use a residue class modulo $D(2)$ to construct the multiplier. This proves Conjectures 15 and 16
of Ufnarovski and \AA{}hlander under the integer-valued interpretation.
We also give a short direct proof of Conjecture 15.
\end{abstract}


\section{How to make two outputs equal}
The ordinary arithmetic derivative takes the value $1$ at every prime,
so any two primes have equal derivatives. What happens if we are free to
choose a different integer at every prime? Write $\N=\{1,2,\ldots\}$.

\begin{theorem}\label{thm:collision}
Suppose $D\colon\N\to\Z$ satisfies
\begin{equation}\label{eq:rule}
  D(xy)=yD(x)+xD(y) \qquad (x,y\in\N).
\end{equation}
There exist $c,n\in\N$ with $D(cn)=D(c(n+1))$.
\end{theorem}

Every $D\colon\Z\to\Z$ satisfying the product rule restricts to such a map.
Thus \cref{thm:collision} gives the collision asked for in Conjecture 16
of~\cite[\S11, p.~19]{ua}. It also rules out a bijection from $\N$ to
$\Z_{\ge0}$, as asserted in Conjecture 15. We take the ring in the
discussion of generalized derivatives in~\cite[Theorem 21]{ua} to be
$\Z$. The choice of codomain matters. With real values, $D(0)=0$ and
$D(x)=x\log \abs{x}$ for $x\ne0$ give a map strictly increasing on $\N$.

Put $L(x)=D(x)/x$ and $\Delta(n)=D(n)-D(n+1)$. Dividing~\eqref{eq:rule}
by $xy$ shows that $L$ is completely additive~\cite[Corollary~2.1]{hmt}. In particular,
\[
  L(xy)=L(x)+L(y),\qquad L(x^k)=kL(x),\qquad L(x^x)=D(x).
\]
The power identity includes $k=0$ because~\eqref{eq:rule} gives $D(1)=0$. Subtracting two instances of~\eqref{eq:rule}
gives $D(cn)-D(c(n+1))=c\Delta(n)-D(c)$, hence
\begin{equation}\label{eq:match}
  D(cn)=D(c(n+1))\quad\Longleftrightarrow\quad L(c)=\Delta(n).
\end{equation}

\subsection*{A direct proof of Conjecture 15}
Suppose $D$ satisfies~\eqref{eq:rule}, is injective and takes all three values $1,2,3$.
Choose $t$ with $D(t)=1$. Then $L({(t^t)}^k)=k$ for every $k\ge0$.
Any positive drop would give a collision by~\eqref{eq:match}, so $D$
is strictly increasing. Now $D(2)\ge1$ and $D(4)=4D(2)\ge4$.
Only the inputs $2,3$ remain for three required outputs, a contradiction.

\section{A collision without prescribed outputs}\label{sec:collision}
If $D(2)=0$, take $c=n=1$. Otherwise, replacing $D$ by $-D$ if
necessary, assume $A=D(2)>0$. Multiplication by $4$ increases $L$
by $A$. We first show that the drops are unbounded, then use this
fixed increment to reach one of them exactly.

\begin{lemma}\label{lem:reverse}
There exist integers $1<u<v$ with $L(u)>\max\{0,L(v)\}$.
\end{lemma}
\begin{proof}
We have $L(4)=A$ and $L(27)=D(3)$. If $D(3)\le0$, take $4,27$.
Otherwise $4^{D(3)}$ and $27^A$ have the same positive value of $L$.
Their parities differ, so we can order them as $x<y$. Choose $h$ with
${(y/x)}^h>4$, using ${(1+t)}^h\ge1+ht$ for $t>0$. Then $u=4x^h$
and $v=y^h$ satisfy $u<v$ and $L(u)=A+L(v)$.
\end{proof}

\begin{lemma}\label{lem:drop}
For every $H>0$ there is an $n\in\N$ with $\Delta(n)>H$.
\end{lemma}
\begin{proof}
Fix $u,v$ as above and put $B=\max\{0,L(v)\}$. Choose an integer $M>0$
large enough that $\eta=M L(u)-(M+1)B>0$.

For $k\ge1$, put $q=u^k$ and choose $j$ with $v^j\le q<v^{j+1}$.
In particular $0\le j<k$. Starting at $X=Mq$, take the first multiple $Y=s v^j$ of $v^j$ strictly greater than $X$. Thus
\[
  0<Y-X\le v^j\le q,\qquad (s-1)v^j\le Mq<Mv^{j+1}.
\]
The second inequality gives $s\le Mv$. This is why we use a nearby
multiple of a power of $v$ instead of comparing $u^k$ and $v^k$
directly. The term $\abs{D(s)}$ is bounded independently of $k$ by $C=\max_{1\le r\le Mv}\abs{D(r)}$. Indeed,
\begin{align*}
  D(X)&=qD(M)+MqkL(u),\\
  D(Y)&=v^{j}D(s)+YjL(v)\le qC+(M+1)qkB.
\end{align*}
Choose $k$ large enough that $D(M)-C+k\eta>H$. Then
\[
  \sum_{n=X}^{Y-1}\Delta(n)=D(X)-D(Y)
  \ge q\bigl(D(M)-C+k\eta\bigr)>qH.
\]
There are at most $q$ summands, so one exceeds $H$.
\end{proof}

\begin{proof}[Proof of \cref{thm:collision}]
By \cref{lem:drop}, in at least one residue class modulo $A$ the drops are unbounded above.
Fix a positive drop $\Delta(x)$ in that class. To realize its residue
using only products and nonnegative powers, put
\[
  w=x^x{\bigl({(x+1)}^{x+1}\bigr)}^{A-1}.
\]
Then $L(w)=D(x)+(A-1)D(x+1)=\Delta(x)+A D(x+1)$.
Choose another drop $\Delta(n)$ in the same class exceeding both
$L(w)$ and $\Delta(x)$. Now $r=(\Delta(n)-L(w))/A$ is a positive
integer. Taking $c=w4^r$ gives $L(c)=\Delta(n)$, as required by~\eqref{eq:match}.
\end{proof}

\section{The role of the elementary argument}
For the ordinary arithmetic derivative, $D(4)=4$ and $D(5)=1$ give
$\Delta(4)=3$. Since $L(4)=1$, we can take $c=4^3=64$ directly.
This gives $D(256)=D(320)=1024$. For a general derivative the step
$A$ may exceed one, and finding a large drop alone does not say that it
is a multiple of $A$. The factor $w$ supplies the missing residue.

\subsection*{A comparison with additive function theory}
One can also obtain the unboundedness of the drops from the following
classical result of K\'atai and M\'at\'e~\cite[p.~305, (C)]{katai}.
If a real additive function $f$ satisfies
$\liminf_{n\to\infty}(f(n+1)-f(n))=0$, then $f(n)=b\log n$
for a constant $b$. Here is how it applies even when $D$ takes both signs.

As in \cref{sec:collision}, assume $D(2)>0$. Suppose $\Delta(n)\le H$ for all $n$, with $H>0$. Then $D(n)+Hn$
is nondecreasing. For $2^{k-1}<n\le 2^k$ we obtain
\[
  -H\le L(n)\le \frac{2^k}{n}\bigl(kL(2)+H\bigr)-H.
\]
Consequently $L(n)=O(\log n)$, and
\[
  L(n+1)-L(n)=\frac{-\Delta(n)-L(n)}{n+1}
  \ge -\frac{H+L(n)}{n+1}.
\]
The lower limit is nonnegative. A strictly positive lower limit would
force at least linear growth, so it is zero. The quoted result gives
$L(n)=b\log n$ with $b>0$ since $L(2)>0$. But then $L(3)/L(2)$
is both rational and equal to $\log 3/\log 2$, contradicting unique
factorization. This replaces \cref{lem:reverse,lem:drop} in \cref{sec:collision}.
The same residue argument then completes the proof.

\minisec{Formal verification}
The Lean formalization is registered as
\href{https://palomar-registry.org/entry?id=PALOMAR-2026-12-20-000015&version=1}%
  {\texttt{PALOMAR-2026-12-20-000015} (v1)}. % chktex 8 -- The registry identifier uses literal hyphens.
It covers the two conjectures for maps $\Z\to\Z$.
The declarations in
\href{https://github.com/gaato/math/blob/6800e9eb8fae39f8d862912632f93ba4c6325278/projects/ufnarovski-ahlander-conjectures-15-16/Solution.lean}%
  {\texttt{Solution.lean}}
are \texttt{conjecture15} and \texttt{conjecture16}.
The latter asserts a collision at distinct positive inputs.
The proof constructs the pair $cn,c(n+1)$ of \cref{thm:collision}. The comparison
with K\'atai and M\'at\'e above is outside the formalization.

\minisec{Use of AI}
Gakuto Furuya directed the research, read both proofs in full and checked selected steps by hand.
OpenAI's GPT-6.3 Astra in ChatGPT suggested using a preimage of $1$ to cancel a positive drop.
GPT-6.3 Astra in Codex developed the three-output proof and the general collision argument, formalized both in Lean and drafted this manuscript.

\end{document}